%% file: masses.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The cost of positive interpolation at Dirichlet zeros},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}

\newcommand{\E}{\mathbb E}
\newcommand{\G}{G_q}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}

\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\st}{\sideset{}{^*}\sum}
\newcommand{\rr}{\operatorname{Re}}
\newcommand{\gr}{\Gamma_{\R}}
\newtheorem{cor}[thm]{Corollary}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries The cost of positive interpolation\\[4pt]at Dirichlet zeros\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $f$ be a nonzero nonnegative smooth function of compact support
to the left of $T$. Concentrate $f$ on one reduced residue class
modulo $q$, with the uniform probability measure on the classes.
We ask for a nonnegative function supported to the right of $T$
whose Fourier coefficients have the same Laplace transforms,
with multiplicities, at all the shifted zeros of the corresponding
primitive Dirichlet $L$-functions.

In the $L^1$ norm with weight $e^{t/2}$ the least cost is of order
$\varphi(q)\log q$. For $-f$ it is of order $\varphi(q)$.
We determine the leading constant for the sum of the two pole
masses when the support of $f$ lies to the left of zero, and
for the single weight $e^{t/2}$ on a family including the prime
moduli. For every modulus we obtain the same leading term for
a single pole mass when the support is moved to the right by
a distance tending to infinity up to
$\frac23\log\log q+\log\log\log q$.
For several classes given by fixed distinct rationals, the
leading coefficient is the largest of the individual ones.
For complex interpolants and every fixed $\beta\ge1/2$,
the least cost with weight $e^{\beta t}$ is of order
$\varphi(q)q^{\beta-1/2}$. The proof uses the explicit formula,
a positive kernel for the zeta zeros and a choice of phases
supported in frequency on the primitive characters.
\end{abstract}
\tableofcontents
\clearpage
\input{problem}
\input{construction}
\input{kernel}
\input{positive}
\input{explicit}
\input{comparison}
\input{delay}
\input{phase}
\input{reciprocal}
\Needspace{10\baselineskip}
\input{several}
\input{references}

\end{document}

%% file: problem.tex
\section{How much mass must move to the right?}\label{sec:price}

Start with a smooth bump in one reduced residue class modulo~$q$.
Can we move it to the right of a prescribed point without changing
what the zeros of Dirichlet $L$-functions see? OpenAI's positive
interpolation theorem \cite[Theorem~1.3]{OAI} gives such a replacement for
each fixed~$q$, even if the input is negative. We ask how the
least possible mass grows with $q$. A difference between the two
signs appears at the weight of the pole in the explicit formula.

For example, take any smooth nonnegative $\phi$ on $\R$ supported
in $[-1,0]$, with maximum one. On the identity class put
$\varphi(q)e^{-t/2}\phi(t)$, and put zero elsewhere. Require the
new functions to be nonnegative and supported in $[1,\infty)$.
For prime $q$, their least total mass with weight $e^{t/2}$,
averaged over the classes, is asymptotic to $(q-1)\log q$.
Changing the sign of the input reduces the cost to order $q$.
The data to be preserved in both problems are as follows.

\subsect{The interpolation conditions}
Let $q\ge3$, $\G=(\Z/q\Z)^\times$ and $d=\varphi(q)$.
We give $\G$ uniform probability measure. For a family of functions
$F=(F_a)_{a\in\G}$ and a character $\chi$ of $\G$ write
\[
  \av{F}(t)=\frac1d\sum_{a\in\G} F_a(t),\qquad
  F_\chi(t)=\frac1d\sum_{a\in\G}\ov{\chi(a)}F_a(t),\qquad
  \wh u(z)=\int_{\R}u(t)e^{zt}\dd t.
\]
We distinguish the identity class $1$ from the principal
character $\mathbf 1$. Let $\chi^\circ$ be the primitive character
inducing $\chi$ and put $L_{\mathbf1}=\zeta$,
$L_\chi(s)=L(s,\chi^\circ)$ otherwise. Let $T\in\R$,
$B>1/2$ and $f\in C_c^\infty((-\infty,T),\R)$, $f\ne0$, be fixed.
The input is
\[
                   h_a(t)=d\ind_{a=1}f(t).
\]
In particular $h_\chi=f$ for every $\chi$. All the results
hold with any one reduced class in place of $1$, by translation.

Write $\cP_q$ for the complex families $P$ of smooth functions
supported in $[T,\infty)$ for which every derivative, including
the function itself, is $O(e^{-Bt})$, and
\begin{equation}\label{eq:zeros}
 (\wh{P_\chi})^{(j)}(\rho-1/2)=
       \wh f^{(j)}(\rho-1/2)
  \qquad(0\le j<\operatorname{ord}_{\rho}L_\chi)
\end{equation}
at every nontrivial zero $\rho$ of each $L_\chi$. The constants
in the decay condition may depend on $P,q$ and the derivative.
We refer to the values and derivatives in \eqref{eq:zeros}
as the jets. We use the zeros in the open strip $0<\rr s<1$
and make no assumption on their real parts there.
Put $\cP_q^+=\{P\in\cP_q:P_a\ge0\text{ for all }a\}$.
For real $\beta$ for which the integrals converge, let
\[
  M_\beta(F)=\int_{\R} e^{\beta t}\av F(t)\dd t,\qquad
  \norm{F}_\beta=\int_{\R} e^{\beta t}\av{\abs{F}}(t)\dd t .
\]
Abbreviate $M_{\pm1/2}$ to $M_\pm$. With these conventions the
poles of the completed zeta function at $1$ and $0$ contribute
$M_+$ and $M_-$, respectively, against suitable test factors.

\subsect{Costs at the two poles}
All asymptotics below are for $q\to\infty$.
Implicit constants may depend on the fixed data $f,T,B$ and
on any further fixed parameters in a statement. Set
\[
      c_f=\max_{t\in\R}e^{t/2}f(t),\qquad v=\sup\supp f .
\]
In particular $c_f=0$ if $f\le0$.

\begin{thm}\label{th:positive}
For every fixed $\kappa\ge e^v$, with
$D_q=\sum_{\chi\bmod q}\log\cond\chi$,
\begin{equation}\label{eq:two}
  c_f D_q-O(d)\le
   \inf_{P\in\cP_q^+}\{M_+(P)+\kappa M_-(P)\}
       \le c_f d\log q+O(d).
\end{equation}
Here $D_q=d\log q+O(d(1+\log\log q))$.
There is a single $P\in\cP_q^+$ with
\begin{equation}\label{eq:upper}
   M_+(P)\le c_f d\log q+O(d),\qquad M_-(P)\ll d.
\end{equation}
For the mass at $1$ alone,
\begin{equation}\label{eq:order}
       \inf_{P\in\cP_q^+} M_+(P)
       \asymp
          \begin{cases}
           d\log q &\text{if } c_f>0,\\
           d &\text{if } c_f=0.
          \end{cases}
\end{equation}
The lower bounds here require only the values in \eqref{eq:zeros}.
\end{thm}

When $v\le0$, taking $\kappa=1$ gives the leading term for the
weight $2\cosh(t/2)$. There is a reason for keeping both poles
in \eqref{eq:two}. A test localized at a point $u<T$ charges
$M_++e^u M_-$. To remove the second term we will compare each
class with a fixed set of classes.

\begin{thm}\label{th:single}
Suppose $c_f>0$ and $q=rQ$, where $r$ is fixed, $(r,Q)=1$, and
\begin{equation}\label{eq:rough}
      \lim_{q\to\infty}\sum_{p\mid Q}p^{-\sigma}=0
                                      \qquad(\sigma>0).
\end{equation}
Here and below $p$ denotes a prime. Then
\[
              \inf_{P\in\cP_q^+} M_+(P)\sim c_f d\log q .
\]
For the lower bound it suffices to interpolate the values for
nonprincipal characters.
\end{thm}

This includes $q$ prime and $q=r p^k$ with $p\to\infty$ and
$k\ge1$ arbitrary. It also gives the asymptotic along integers
with a bounded number of prime factors counted with multiplicity.
Indeed from any such sequence one may extract a subsequence
on which each prime factor is constant or tends to infinity.
An increasing power of a fixed prime does not satisfy
\eqref{eq:rough} for fixed $r$.

\begin{thm}\label{th:delay}
Suppose $f\ge0$. Both assertions hold over all integers $q\to\infty$.
\begin{enumerate}
\item In the definition of $\cP_q^+$ replace the left endpoint $T$
by $T_q$ with
\[
  T_q\longrightarrow\infty,\qquad
  T_q\le \tfrac23\log\log q+\log\log\log q+O(1).
\]
Then $\inf_{P\in\cP_q^+}M_+(P)\sim c_f d\log q$.
\item With $T$ fixed we have
\[
      \inf_{\substack{P\in\cP_q^+\\M_-(P)=c_q}}
                    M_+(P)\sim c_f d\log q
\]
whenever $d/((\log q)^{2/3}\log\log q)=o(c_q)$ and
$0<c_q=o(d\log q)$. In particular we may take
$c_q=C d(\log q)^{-2/3}$ for any fixed $C>0$.
\end{enumerate}
\end{thm}

In the first case the support condition makes the mass at $0$
negligible relative to the mass at $1$. In the second we prescribe
a small mass at $0$ directly. To reach the stated range of delays
we use a lower sieve weight, as explained in
Section~\ref{sec:delay}.

\Needspace{7\baselineskip}
\subsect{Complex interpolants}
The cost of allowing either sign is measured in absolute value
before we average over the classes.

\begin{thm}\label{th:complex}
For each fixed $1/2\le\beta<B$,
\begin{equation}\label{eq:complex}
           \inf_{P\in\cP_q}\norm{P}_\beta
                  \asymp d q^{\beta-1/2}.
\end{equation}
The same estimate holds for $\cP_q^+$ if $\beta>1/2$.
Put $m=q/2$ when $q\equiv2\bmod 4$, and $m=q$ otherwise.
The lower bound holds with \eqref{eq:zeros} imposed only
on the characters of conductor $m$, with the full jets.
\end{thm}

For a positive bump the factor $\log q$ in \eqref{eq:order}
is thus the price of positivity at $\beta=1/2$.
Above this threshold both costs have the same order. In fact
an interpolant of the optimal order for $\beta>1/2$ must pay
a fixed proportion of its norm within bounded distance of $\log q$.
We prove this in Section~\ref{sec:reciprocal}.

\subsect{What is being varied}
The half-line theorem of OpenAI
\cite[Definition~1.2 and Theorem~1.3]{OAI} prescribes the
Fourier matrices at the zeros of the completed Artin functions
for a given finite Galois extension. For the cyclotomic extension
$\Q(\exp(2\pi i/q))$, the matrices reduce to the scalar
coefficients above. The use of primitive functions includes the
local factors at ramified primes. At fixed extension, one can
prescribe any positive value of $M_-$ on a right half-line
\cite[Corollary~6.13]{OAI}. Theorem~\ref{th:delay} estimates
the least cost in $M_+$ of prescribing certain values of $M_-$
as the extension changes.

The positive Hermite interpolation problem of
\cite[Theorem~6.4 and Remark~6.12]{OAI} asks for data separately
at every label for an abstract set of frequencies, with a common
allowance at frequency zero. Chen \cite[abstract]{Chen} studies
the growth of the constants in that problem on the line and on
half-lines. In \eqref{eq:zeros} each frequency constrains the
coefficient of its own character. We use the conductors, the local
factors and the functional equations of these particular functions.
In another direction Bondarenko, Radchenko and Seip
\cite[Theorem~1.1]{BRS} recover even functions in a strip from
data at zeta zeros and Fourier data at scaled logarithms of
integers. Our task is to change support while preserving the zero
data.

\subsect{A change of scale}
For a test near $\log X$, translate the input and the half-line
by $\log X$. Translation multiplies the transforms by $X^z$
and preserves matching through each required order. It multiplies
$M_+$ by $\sqrt X$ and $M_-$ by $1/\sqrt X$. For a positive
bump in one class, an estimate charging the full new $M_+$
therefore pays a factor of order $d\log q$ relative to the
original mass. This comparison alone gives no bound on the error
in counting primes in progressions.

In Section~\ref{sec:several} we also allow a fixed finite set
of classes given by distinct rationals. A single positive
correction suffices for all of them. The leading coefficient in
\eqref{eq:two} is then the maximum of the individual coefficients.

\subsect{Two parts of the argument}
We first construct a signed interpolant by removing finitely
many Euler factors. This puts its support to the right of $T$.
The correction of the pole at $1$ is spread equally over the
classes. Up to $\log q+O(1)$ any one class then has at most one
additional term to control. A positive function annihilating the
zeta zeros covers the negative part, at a cost of $d c_f$
per unit of length. Sections~\ref{sec:formula}
and~\ref{sec:comparison} prove the matching lower bounds by
the explicit formula.

For complex interpolants the prime terms no longer have a
useful sign. We divide by the reflected $L$-function instead.
Its functional equation introduces a Gauss sum. In
Section~\ref{sec:phase} we modify the additive phase on each
prime dividing $m$ exactly once to keep a uniform bound when
summing only over primitive characters. Integrating a quotient
of gamma factors before summing over the coefficients of the
reciprocal series gives the endpoint $\beta=1/2$.

%% file: construction.tex
\section{A signed construction with an arbitrary delay}\label{sec:construction}

Write $u=\inf\supp f$, so that $\supp f\subset[u,v]$ with $v<T$.
A Dirichlet series supplies translated copies of $f$. Its first
term removes the input. We want the second surviving term to start
strictly after $T$, and we want the translates to decay rapidly
after we combine them.

Choose a fixed integer $A\ge2$ so large that
$t_0=u+\log A>T$. Let $W=\prod_{p\le A}p$. Define
\begin{align}
 H_a(t)&=d\sum_{\substack{n\ge1,\ n\equiv a\bmod q\\(n,W)=1}}
                         \frac{f(t-\log n)}{\sqrt n},\label{eq:H}\\
 R(t)&=\sqrt A\av H(t-\log A),\qquad
             P^0_a(t)=h_a(t)-H_a(t)+R(t).\label{eq:P0}
\end{align}
The term $n=1$ in $H$ is $h$. All other $n$ are greater
than $A$, and $R$ starts at $t_0$. Thus $P^0$ vanishes for
$t<t_0$. The sums are locally finite.

\begin{prop}\label{prop:signed}
The family $P^0$ belongs to $\cP_q$. For each fixed $\beta\ge1/2$,
\begin{equation}\label{eq:mass0}
                     \norm{P^0}_\beta\ll d q^{\beta-1/2}.
\end{equation}
Let $L=\log q+u-1$. Uniformly for $a\in\G$,
\begin{align}
 h_a(t)-H_a(t)&\ge-d c_f e^{-t/2} &&(t\le L),\label{eq:negative}\\
 \abs{(P^0_a)^{(j)}(t)}
   &\ll_{j,N} d e^{-t/2}(e^t/q)^{-N}
          &&(t\ge L,\ j\ge0,\ N>0).\label{eq:poisson}
\end{align}
\end{prop}

\begin{proof}
Put $s=1/2-z$ and let $L^{(qW)}(s,\ov\chi)$ denote the primitive
function of $\ov\chi$ with all Euler factors at primes dividing $qW$
removed. For $\rr s>1$,
\begin{equation}\label{eq:factor}
  \wh f(z)-\wh{P^0_\chi}(z)
       =\wh f(z)L^{(qW)}(s,\ov\chi)
                   (1-\ind_{\chi=\mathbf 1}A^{1-s}).
\end{equation}
Indeed, the average in $R$ leaves only the principal character.
The last factor cancels the pole of zeta. Removing an Euler factor
introduces a polynomial in $p^{-s}$ and does not remove a zero.
At $z=\rho-1/2$ we have $s=1-\rho$, a zero of $L_{\ov\chi}$
of the required multiplicity by the functional equation
\cite[Chapter 5]{IK}. To continue \eqref{eq:factor} it remains
to prove the decay.

Let $X=e^t$ and $w_0(y)=y^{-1/2}f(-\log y)$ for $y>0$, extended
by zero elsewhere. This is smooth with compact support away from
zero. By inclusion-exclusion $H_a$ is a sum, with coefficients
$d X^{-1/2}\mu(k)$, over $k\mid W$ with $(k,q)=1$, of
\[
            \sum_{\substack{n\equiv a\bmod q\\n\equiv0\bmod k}}
                         w_0(n/X).
\]
Each inner sum runs over one progression of step $kq$.
With $\widetilde w_0(\xi)=\int w_0(y)\exp(-2\pi i y\xi)\dd y$,
Poisson summation gives the zero frequency $X\widetilde w_0(0)/(kq)$.
For $X\ge c q$, $c>0$ fixed, the remaining frequencies are
bounded in modulus by
\[
   \frac{X}{kq}\sum_{l\ne0}\abs{\widetilde w_0(lX/(kq))}
                  \ll_{c,N,W}(X/q)^{-N}.
\]
Thus the main term of $H_a$ is
\begin{equation}\label{eq:leading}
  \frac{d\sqrt X}{q}\widetilde w_0(0)
                  \prod_{\substack{p\mid W\\p\nmid q}}(1-1/p).
\end{equation}
It is independent of $a$. The change $X\mapsto X/A$ and the
factor $\sqrt A$ in $R$ reproduce \eqref{eq:leading} exactly.
Use $c=e^{u-1}/A$ for both sums when $t\ge L$. The proof
is unchanged with $f^{(j)}$ in place of $f$. For large $q$
the term $h$ vanishes in this range. This proves \eqref{eq:poisson},
and hence \eqref{eq:factor} by analytic continuation.
For bounded $q$ we can increase the constants on compact intervals.

If $t\le L$, an integer contributing to $H_a(t)$ satisfies
$n\le e^{t-u}\le q/e$. There is at most one such integer in
the class. For each of them
$n^{-1/2}f(t-\log n)\le c_f e^{-t/2}$. Removing the term
$n=1$ gives \eqref{eq:negative}.

Finally, on $t\le L$ the integrals of the absolute values of
$H$ and $R$ with weight $e^{\beta t}$, averaged over the classes,
are bounded by a constant times
\begin{equation}\label{eq:count}
       \sum_{\substack{1\le n\le q\\(n,q)=1}} n^{\beta-1/2}
                     \le d q^{\beta-1/2}.
\end{equation}
Here the factor $d$ in \eqref{eq:H} cancels against the
probability of one class. The same norm of $h$ is bounded.
Integrating \eqref{eq:poisson} with $N>\beta-1/2$ completes
the proof.
\end{proof}

The difference between \eqref{eq:negative} and \eqref{eq:count}
will matter for positivity. A correction applied equally to all
classes must cover the most negative value at each $t$. The term
$R$ is already an average, so covering its negative part will
cost only $O(d)$ at the critical weight.

%% file: kernel.tex
\section{A positive kernel for the zeta zeros}\label{sec:kernel}

A function added to every class changes only the coefficient of
the principal character. We construct a positive function whose
transform vanishes at the required zeta zeros. The existence of
a nonnegative function with these zeros also follows by adding a
bump to a positive interpolant of its negative \cite[after Theorem~1.3]{OAI}.
The following construction gives strict positivity on the whole
open half-line and uses only the zeta function.

\begin{lem}\label{lem:kernel}
Given $B'>1/2$, there is a real smooth function $Q$ supported
in $[0,\infty)$ and positive for $t>0$, with
$Q^{(j)}(t)\ll_j e^{-B't}$ for every $j\ge0$. It satisfies
$\wh Q(1/2)=1$ and $\wh Q$ vanishes at every $\rho-1/2$
for $\rho$ a nontrivial zero of $\zeta$, to at least the
multiplicity of $\rho$.
\end{lem}

\subsect{A low-order example}
For $X=e^t\ge1$ put
\[
  Q_0(t)=X^{-1/2}\sum_{n\le X}(-1)^{n-1}\frac nX(1-n/X)
\]
and take $Q_0(t)=0$ for $t<0$. As a function of $X$,
$X^{5/2} Q_0(\log X)$ is continuous and affine between integers.
At $X=2j$ its value is $j$, and at $X=2j+1$ it is zero, by
summing $(-1)^{n-1}n(X-n)$ in pairs. In particular $Q_0\ge0$
and $Q_0(t)\ll e^{-3t/2}$. With $s=1/2-z$,
\[
   \wh Q_0(z)=\frac{\eta(s)}{(s+1)(s+2)},\qquad
                  \eta(s)=(1-2^{1-s})\zeta(s).
\]
To see this, integrate first for $\rr s>1$ and substitute $n/X$
in each term. Analytic continuation gives the identity up to the
boundary of convergence. Smoothing with a positive bump suffices
for small decay rates. For general $B'$ the real zeros of
$\eta$ on the negative axis must be taken into account.

\subsect{Convolution with a gamma density}
We use the following elementary observation.
\begin{lem}\label{lem:gamma}
Let $R_0$ be a continuous real function supported in $[0,\infty)$,
strictly positive on $(0,c)$ for some $c>0$. Suppose
$R_0(t)e^{bt}$ is integrable and
\[
         \int_0^\infty R_0(t)e^{-st}\dd t>0
                    \qquad(s\ge-b,\ s\text{ real}).
\]
Then for every sufficiently large integer $N$, the convolution
$R_0*g_N$ with $g_N(t)=\ind_{t>0}t^{N-1}e^{-bt}/(N-1)!$
is strictly positive for all $t>0$.
\end{lem}

\begin{proof}
Divide by $g_N(t)$. The sign is that of
\[
     \int_0^t R_0(u)e^{bu}(1-u/t)^{N-1}\dd u .
\]
If the assertion fails, take a sequence of nonpositive values
with $N\to\infty$ and pass to a subsequence on which $(N-1)/t$
has a limit in $[0,\infty]$. If the limit is finite, say $\lambda$,
then $t\to\infty$ and the integrals tend by dominated convergence
to the strictly positive transform at $s=\lambda-b$.

Otherwise we can assume $t>c$. The part from $[c,t]$ is bounded
in absolute value by $\norm{R_0 e^{b\cdot}}_1(1-c/t)^{N-1}$,
where the norm here denotes ordinary Lebesgue integral of absolute
value. The part from $[c/4,c/2]$ is bounded below by a positive
constant times $(1-c/(2t))^{N-1}$. The ratio of the two bounds
is $O(\exp(-(N-1)c/(2t)))$. The rest of $[0,c]$ contributes
nonnegatively. This gives the other contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:kernel}]
Choose $b>B'-1/2$, $b'>b$ and $\delta>0$ such that $b+\delta<b'$
and $[b,b+\delta]$ contains no even integer. For a sufficiently
large integer $k$ put
\[
             D(s)=\frac{\eta(s)}
               {(s+b')^k\prod_{0<2j<b}(s+2j)} ,
\]
where $j$ is a positive integer. After removing the indicated
simple zeros, $D$ is holomorphic on $\rr s\ge-b-\delta$
and positive for real $s\ge-b$. Indeed $\eta(s)>0$ for $s>0$
by the alternating series, $\eta(0)=1/2$, and the functional
equation of zeta gives exactly the simple zeros at negative
even integers on the negative real axis. The denominator
changes sign at each of those zeros in the interval.

Let
\[
       R_0(t)=\frac1{2\pi i}\int_{\rr s=2}D(s)e^{st}\dd s .
\]
The usual polynomial bound for $\zeta$ in fixed vertical strips
away from the pole \cite{Tit} allows us to take $k$ so large
that $D$ is $O((1+|\rr s|+|\Im s|)^{-2})$ in the strip
$-b-\delta\le\rr s\le2$. Thus $R_0$ is continuous, and moving
the line to $-b-\delta$ gives $R_0(t)\ll e^{-(b+\delta)t}$ for
$t\ge0$. On the original line, expand $\eta$ as a Dirichlet series.
Each denominator factor $s+a$ contributes the inverse kernel
$\ind_{t\ge0}e^{-at}$ by convolution. The resulting convolution
is translated by $\log n$ with coefficient $(-1)^{n-1}$ for
each $n\ge1$. It follows that $R_0$ is real, supported in
$[0,\infty)$ and strictly positive on $(0,\log 2)$.
Its Laplace transform with kernel $e^{-st}$ equals $D(s)$
by inversion and continuation.

Apply Lemma~\ref{lem:gamma} and put
$Q_1(t)=e^{-t/2}(R_0*g_N)(t)$. Then
\[
              \wh Q_1(z)=D(s)/(s+b)^N,\qquad s=1/2-z.
\]
The nontrivial zeros in the assertion follow by the symmetry
$\rho\mapsto1-\rho$ of the zeta zeros. Since
$Q_1(t)\ll (1+t)^{N-1}e^{-(b+1/2)t}$ on $t\ge0$, convolving
with a smooth function supported on $[0,1]$ and positive on
$(0,1)$ gives all the required derivative bounds. This last
convolution is positive for every $t>0$. Divide by its finite,
strictly positive mass at $1/2$.
\end{proof}

%% file: positive.tex
\section{Paying for positivity}\label{sec:positive}

We now construct the upper bounds in Theorems~\ref{th:positive}
and~\ref{th:complex}. We may suppose $q$ is large enough that
$L=\log q+u-1>\max(t_0,T+1)$. Choose $B'>B$, take $Q$ as in
Lemma~\ref{lem:kernel}, and fix
$0<\epsilon<\min(1,t_0-T)$. We add the same nonnegative
corrections to every class in \eqref{eq:P0}. A translate
$Q(t-y)$ with $y\ge T$ has the required support and changes none
of the jets. Its cost at weight $e^{\beta t}$ is
\begin{equation}\label{eq:translate}
                     e^{\beta y}\wh Q(\beta)\qquad(\beta\le B).
\end{equation}
All constants denoted by $C$ in the majorants below may be
increased independently of $q$.

\subsect{The correction of the pole}
On $t\le L$ the negative part of $R$ is bounded by
\[
  U_0(t)= C\sum_{\substack{1\le n\le q\\(n,q)=1}}
      n^{-1/2} Q(t-\log(An)-u+\epsilon).
\]
Indeed a term of $R$ requires $t-\log(An)\in[u,v]$, hence
$n<q$, and the minimum of $Q$ on $[\epsilon,v-u+\epsilon]$
is positive. The earliest translate starts at $t_0-\epsilon>T$.
By \eqref{eq:translate} and \eqref{eq:count}, its total cost,
summing over $n$, is $O_\beta(dq^{\beta-1/2})$ for $1/2\le\beta<B$.

\subsect{The interval of length $\log q+O(1)$}
To cover \eqref{eq:negative} on $[t_0,L]$ start with
\[
             U_1(t)=d c_f\int_T^L e^{-y/2}Q(t-y)\dd y .
\]
On that interval this is exactly
$d c_f e^{-t/2}\int_0^{t-T}e^{x/2}Q(x)\dd x$.
Since $\wh Q(1/2)=1$, the shortfall is at most
\[
  d c_f e^{-t/2}\int_{t-T}^{\infty}e^{x/2}Q(x)\dd x
                                    \ll d c_f e^{-B't}.
\]
It is therefore enough to add
\[
           U_2(t)=C d c_f\sum_{j\ge0}e^{-B'j}
                                      Q(t-t_0-j+\epsilon).
\]
Use the $j$th term on $[t_0+j,t_0+j+1]$. At every fixed weight
$\beta<B$ this costs $O_\beta(d)$ by a geometric series.
The cost of $U_1$ is
\begin{equation}\label{eq:maincost}
       d c_f \wh Q(\beta)\int_T^L e^{(\beta-1/2)y}\dd y .
\end{equation}
This is $d c_f(L-T)$ at $\beta=1/2$ and $O(d)$ at $\beta=-1/2$.
For fixed $1/2<\beta<B$ it is $O_\beta(d q^{\beta-1/2})$.
When $f\le0$ we have $U_1=U_2=0$.

\subsect{The end of the range}
On $[L+j,L+j+1]$, $j\ge0$, cover the negative part of $P^0$
directly from \eqref{eq:poisson}, using the corresponding
summand of
\[
         U_3(t)= C_N d e^{-L/2}\sum_{j\ge0}
              e^{-(N+1/2)j}Q(t-L-j+1),\qquad N>B'.
\]
Here the minimum of $Q$ on $[1,2]$ suffices. The cost is
$O_\beta(d q^{\beta-1/2})$ for $1/2\le\beta<B$.

It follows that $P_a=P_a^0+\sum_{j=0}^3 U_j$ is nonnegative.
All the sums of translates are locally finite. The exponential
bounds for the derivatives of $Q$ show that those of the infinite
sums are $O_q((1+t)e^{-B't})$ for large $t$, within the required
decay. The sums and the integral preserve the zeros of $\wh Q$
with multiplicity by absolute convergence on compact subsets
of $\rr z<B'$. Consequently $P\in\cP_q^+$.

Proposition~\ref{prop:signed} and \eqref{eq:maincost} give
\eqref{eq:upper} and the asserted upper bounds for $\beta>1/2$.
In bounding $M_-$, terms other than $U_1$ cost $O(d)$ since
$e^{-t/2}\le e^{-T}e^{t/2}$ on their support.
The same construction works for the finitely many smaller $q$
by taking the tail correction from $\max(t_0,T+2)$ onwards and
covering the initial compact piece by a multiple of $Q(t-T)$.

%% file: explicit.tex
\section{The lower bound from the explicit formula}\label{sec:formula}

For a test to the left of $T$, the conductor term vanishes on an
interpolant and remains on the input. All the off-diagonal terms
on a nonnegative interpolant have the same sign. We give the
formula with the averages at the ramified primes, since those
averages will also enter the proof of Theorem~\ref{th:single}.

\subsect{Local averages}
For $r\mid q$, let $A_r$ be the average over the fibre of
$\G\to(\Z/r\Z)^\times$. Write $(A_r F)_a$ for its value at the
class of $a\bmod r$, also when $a$ is only given modulo $r$.
Define
\begin{equation}\label{eq:L}
       \cL=(\log q)I-
          \sum_{p\mid q}(\log p)\sum_{j=1}^{v_p(q)} A_{q/p^j}.
\end{equation}
The multiplier of $A_r$ on $\chi$ is $1$ if $\cond\chi\mid r$
and zero otherwise. Thus the multiplier of $\cL$ is
$\log\cond\chi$. For $n=p^k$ put $q_p=q/p^{v_p(q)}$ and set
\[
      (B_n^+F)_a=(A_{q_p}F)_{an},\qquad
      (B_n^-F)_a=(A_{q_p}F)_{a/n},
\]
with both indices taken modulo $q_p$. These are positive operators
with multipliers $\chi^\circ(n)$ and $\ov{\chi^\circ(n)}$.
Indeed a conductor divisible by $p$ gives zero. Otherwise the
character factors through the units modulo $q_p$.
All the operators commute.

\subsect{The two archimedean kernels}
For a smooth compactly supported test $b$ and $j=0,1$ let
\begin{align}
 D_j b(t)={}&-(\gamma+\log\pi)b(t)\notag\\
   &+\int_0^\infty
        \frac{2e^{-2x}b(t)-e^{-(1/2+j)x}
                    (b(t+x)+b(t-x))}{1-e^{-2x}}\dd x,
                                                 \label{eq:digamma}\\
 D_+={}&(D_0+D_1)/2,\qquad D_-=(D_0-D_1)/2 .\notag
\end{align}
Here $\gamma$ is Euler's constant. The numerator vanishes to first
order at zero, also after differentiation in $t$. These operators
are symmetric under integration against a second smooth compactly
supported function, by truncation, translation and passage to the
limit. They give smooth functions of size $O_b(e^{-|t|/2})$
outside a compact interval.

For $b\ge0$, $b\ne0$, one has
\begin{equation}\label{eq:signs}
        D_- b(t)<0,\qquad D_+b(t)\le C_b b(t).
\end{equation}
In fact
\[
 D_- b(t)=-\frac12\int_0^\infty
       \frac{e^{-x/2}}{1+e^{-x}}(b(t+x)+b(t-x))\dd x .
\]
At every zero of $b$, \eqref{eq:digamma} is strictly negative.
The closed set where $D_+b\ge0$ is therefore compact and
contained in $\{b>0\}$. This proves \eqref{eq:signs}.

\subsect{The formula in one class}
With $b_\pm=\int e^{\pm t/2}b(t)\dd t$, define
\[
  S_a(F,b)=\sum_{\chi\bmod q}\chi(a)
       \sum_{\rho_\chi}\wh{F_\chi}(\rho_\chi-1/2)
                         \wh b(1/2-\rho_\chi),
\]
where the inner sum counts the nontrivial zeros with multiplicity.
For $F=h$ or $F\in\cP_q$,
\begin{align}
 S_a(F,b)={}& M_+(F)b_-+M_-(F)b_+
                   +\int b(t)(\cL F)_a(t)\dd t\notag\\
 &+\int\big(D_+b(t)F_a(t)+D_-b(t)F_{-a}(t)\big)\dd t
                                                  \notag\\
 &-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\int
         \big(b(t-\log n)(B_n^+ F)_a(t)
               +b(t+\log n)(B_n^- F)_a(t)\big)\dd t .
                                                  \label{eq:weil}
\end{align}
Only prime powers occur, with von Mangoldt weight $\Lambda(p^k)=\log p$.

We recall the derivation from Weil's explicit formula
\cite{Weil,Weil2}. For the signed form on a Galois group
see \cite[Proposition~2.4]{OAI}. For compactly supported $F$,
apply the contour
argument to
\[
      \wh{F_\chi}(s-1/2)\wh b(1/2-s)
\]
and the logarithmic derivative of
$(\cond\chi)^{s/2}\gr(s+j)L_\chi(s)$, where
$\gr(s)=\pi^{-s/2}\Gamma(s/2)$ and $\chi(-1)=(-1)^j$.
Move the line from $\rr s=2$ to $\rr s=-1$ and use the functional
equation on the second line. One may use the heights described
in Section~\ref{sec:reciprocal} for each character. The poles
at $1,0$ of the completed principal function give the two masses.
The conductor contributes $\log\cond\chi$. The prime series on
the first line has factor $-\Lambda(n)\chi^\circ(n)n^{-s}$.
Inversion pairs $F_\chi(t)$ with $b(t-\log n)$ and leaves
$n^{-1/2}$. The other line gives the opposite translation with
$\ov{\chi^\circ(n)}$.

For the two gamma terms move to the middle line and use
\[
  \frac{\Gamma'}{\Gamma}(w)=-\gamma+
        \int_0^\infty\frac{e^{-v}-e^{-wv}}{1-e^{-v}}\dd v
                                      \qquad(\rr w>0)
\]
from the partial fractions of the logarithmic derivative.
The substitution $v=2x$ gives \eqref{eq:digamma} after inversion.
One can first cut off at $v=\epsilon>0$ and use the cancellation
in the numerator at zero. Summing over $\chi$ now gives
\eqref{eq:weil}, the even and odd projections supplying $F_a$
and $F_{-a}$. For general $F$ use smooth truncations to the right.
The transforms at the zeros are uniformly bounded for fixed $q$
by the exponential decay, and $\wh b$ decreases faster than any
power there. The zero sum converges absolutely by the usual
zero count \cite[Chapter 5]{IK}. The prime sums converge absolutely
since $B>1/2$ and $F$ is supported on a right half-line.
This justifies the limit on both sides.

\subsect{A test outside the support}
Suppose $P\in\cP_q^+$ and $b\ge0$ is smooth, nonzero and
compactly supported in $(-\infty,T)$. By \eqref{eq:signs}
and \eqref{eq:zeros},
\begin{equation}\label{eq:upperS}
      S_a(h,b)=S_a(P,b)\le b_- M_+(P)+b_+ M_-(P).
\end{equation}
Only the values at the zeros were used.

For $h$, the conductor term at $a=1$ is exactly
\begin{equation}\label{eq:conductor}
           D_q\int f(t)b(t)\dd t,\qquad
  D_q=d\left(\log q-\sum_{p\mid q}\frac{\log p}{p-1}\right).
\end{equation}
Indeed, for $p^l\parallel q$,
$\sum_{j=1}^{l}\varphi(q/p^j)/\varphi(q)=1/(p-1)$.
Also $D_q=\sum_{\chi\bmod q}\log\cond\chi$ by the trace
of \eqref{eq:L}. Splitting the prime sum at $\log q$, using
Mertens' estimate below it and $\sum_{p\mid q}\log p\le\log q$
above it, gives $D_q=d\log q+O(d(1+\log\log q))$.

With the support of $b$ in any fixed compact interval, the other
terms of \eqref{eq:weil} for $h$ cost $O(d\int b)$. There are
only boundedly many prime powers, and we transfer the gamma
operators to $f$ by symmetry. Thus the constant is independent
of the derivatives of $b$. Divide \eqref{eq:upperS} by $b_-$
and concentrate $b$ at any $y\in\supp f$. We obtain
\begin{equation}\label{eq:local}
         M_+(P)+e^y M_-(P)\ge D_q e^{y/2} f(y)-O(d).
\end{equation}
When $c_f>0$, take a point of maximum. This gives the lower
bound in \eqref{eq:two}, and $M_-(P)\le e^{-T}M_+(P)$ gives
the required order for $M_+(P)$.

If $f\le0$, choose $a=-1$ in \eqref{eq:upperS} and keep $b$
fixed. Since $-1\ne1$ modulo $q$, the diagonal part of
\eqref{eq:L} vanishes. All the subtracted averages in that
formula and all the prime terms contribute nonnegatively.
The gamma term is $d\int f D_-b>0$, a positive fixed multiple
of $d$, while the two masses of $h$ cost $O(1)$. This proves
$M_+(P)\gg d$ and completes Theorem~\ref{th:positive}.

%% file: comparison.tex
\section{Removing the mass at zero}\label{sec:comparison}

The loss in using $M_-\le e^{-T}M_+$ in \eqref{eq:local} is
a constant factor. We avoid it by subtracting an average over
a fixed fibre modulo $r$ in \eqref{eq:weil}. The pole terms
then cancel, but the terms of the prime sum lose their sign.
We need the following one-sided comparison on each fixed compact
interval.

\begin{lem}\label{lem:local}
Let $q=rQ$ satisfy the assumptions of Theorem~\ref{th:single}.
Put $H_0=d\log q$. Suppose $P_a\ge0$ have the support and
decay required in Section~\ref{sec:price}, satisfy
\eqref{eq:zeros} for $j=0$ and all nonprincipal characters,
and have $M_+(P)\le C H_0$ with $C$ fixed.
For any fixed nonnegative $b\in C_c^\infty(\R)$ we have
\begin{equation}\label{eq:compare}
  \int b(t)P_a(t)\dd t\ge\int b(t)(A_rP)_a(t)\dd t-o(H_0)
\end{equation}
uniformly in $a$ and in $P$ under these conditions.
\end{lem}

\begin{proof}
Write $X_a=\int bP_a$ and assume $b\ne0$. First we claim that
for some fixed $C_b>0$ the pointwise inequality
\begin{equation}\label{eq:differential}
               (\cL+C_b I)X\ge-C_b H_0
\end{equation}
holds. Subtract the average over the group in \eqref{eq:weil},
or equivalently remove the principal character in the zero sum.
The remaining sums for $P$ and $h$ agree. For $h$ the resulting
quantity is bounded below by $-O_b(H_0)$ by \eqref{eq:L} and
compact support. For $P$ the two masses cancel. The conductor
term is $\cL X$ since $\cL$ kills constants. The gamma terms
at $a$ contribute at most $C_b X_a$ by \eqref{eq:signs},
and the subtracted average of the gamma terms is $O_b(M_+(P))$.

The terms of the prime sum at $a$ are nonpositive. For the
subtracted average, both $B_n^\pm$ preserve the group average
and
\[
  \sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
     \big(b(t-\log n)+b(t+\log n)\big)\ll_{b,T} e^{t/2}
                                           \quad(t\ge T).
\]
Indeed, in the first sum $n\asymp_b e^t$ and one uses
$\sum_{n\le x}\Lambda(n)\ll x$. In the second sum $n$ stays
bounded. This proves \eqref{eq:differential}.

We next compute the semigroup of $\cL$. For $s>0$ choose
independent exponents $e_p\in\{0,\ldots,v_p(q)\}$ with
\[
          \Pr(e_p\ge j)=p^{-sj}\qquad(0\le j\le v_p(q)).
\]
For $D=\prod_{p\mid q} p^{e_p}$ we have
\begin{equation}\label{eq:semigroup}
           \exp(-s\cL)=\E A_D .
\end{equation}
Both operators have multiplier $(\cond\chi)^{-s}$, since this
is the probability that $\cond\chi$ divides $D$. In particular
the semigroup is positive and preserves constants.

Integrate the derivative of $\exp(-s(\cL+C_bI))X$ from
$0$ to $\sigma>0$. By \eqref{eq:differential} the derivative
is at most $C_b H_0$ componentwise. Since $X\ge0$, we may then
keep only the event $D=r$ in \eqref{eq:semigroup}, obtaining
\[
 X_a\ge e^{-\sigma C_b}r^{-\sigma}
       \prod_{p\mid Q}(1-p^{-\sigma})(A_r X)_a
                  -C_b\sigma H_0 .
\]
We have $(A_r X)_a\ll_{r,b}H_0$ by positivity. First let
$q\to\infty$ at fixed $\sigma$, using \eqref{eq:rough},
then let $\sigma\downarrow0$. This gives \eqref{eq:compare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:single}]
By \eqref{eq:upper}, it is enough to prove the lower bound
for $P$ as in Lemma~\ref{lem:local} with $C>c_f$. Fix a nonzero
nonnegative smooth $b$ with compact support in $(-\infty,T)$.
Apply $I-A_r$ to \eqref{eq:weil} and evaluate at $1$.
For $h$, the $A_r$ term in the zero sum is $O_{b,r}(1)$.
Only characters modulo $r$ remain, with the same primitive
functions and the same input transforms for every $q$.
By \eqref{eq:conductor},
\[
          ((I-A_r)S(h,b))_1=H_0\int fb+o(H_0).
\]
For $P$, which has the same projected zero sum, the conductor
term vanishes by support and the pole terms vanish by projection.
We estimate the gamma and prime terms separately.

Choose $K$ large and fixed. On $[T,\infty)$ the weights
$-D_\pm b$ are positive. Multiply them by a nonnegative smooth
cutoff, bounded by one, equal to one on $[T,K]$ and supported
in a compact interval to the right of $\supp b$.
Lemma~\ref{lem:local} bounds the resulting gamma terms in the
difference from above by $o_{b,K}(H_0)$. For the tails discard
the nonpositive terms from the class itself, and use
$(A_rP)_a\le\varphi(r)\av P$. The upper bound for these tails
is $O_{b,r}(e^{-K}M_+(P))$.

The terms in $b(t+\log n)$ vanish identically on the support of
$P$. For every $n\le K$ apply \eqref{eq:compare} to $b(t-\log n)$
and then apply $B_n^+$ to both sides. Since $A_r$ commutes with
this positive averaging operator, the sum of those terms in the
difference is at most $o_{b,K}(H_0)$.
For $n>K$ we again discard the nonpositive terms. If $n=p^j$
and $p\nmid r$, then $(A_r B_n^+P)_1=(A_r P)_n$, even when
$p\mid q$. This follows by reduction modulo $r$ or by the
multipliers. When $p\mid r$ we use $\varphi(r)\av P$ instead.
The total weight of the powers of primes dividing $r$ at time $t$
is $o_{b,r}(e^{t/2})$ as $t\to\infty$, since only boundedly many
of them are in a fixed multiplicative interval.

For each reduced class $a\bmod r$, the prime number theorem in
a fixed progression \cite{MV}, followed by partial summation, gives
\[
       \sum_{\substack{n\ge2\\n\equiv a\bmod r}}
          \frac{\Lambda(n)}{\sqrt n} b(t-\log n)
       = \left(\frac{b_-}{\varphi(r)}+o_{b,r}(1)\right)e^{t/2}
                                      \qquad(t\to\infty).
\]
The coefficient follows by substituting $y=t-\log x$ in
$\int_0^\infty b(t-\log x)\dd x/\sqrt x$.
The tail in question is supported on $t\ge\log K+\inf\supp b$.
Majorize the sum on each class by the full sum and integrate
against $(A_r P)_a(t)$. Summing the $\varphi(r)$ classes yields
\[
   H_0\int fb
       \le (b_-+o_{b,r;K\to\infty}(1))M_+(P)+o_{b,r,K}(H_0).
\]
First let $q$ tend to infinity and then $K$. Finally take
$b$ concentrating at a point where $e^{t/2}f(t)=c_f$.
This proves the assertion.
\end{proof}

The order of the limits matters. Lemma~\ref{lem:local} is used
for finitely many fixed translates at a time. The remaining
averages use prime distribution only modulo the fixed $r$.

%% file: delay.tex
\section{A moving half-line and a prescribed mass}\label{sec:delay}

Fix $f\ge0$. If the starting point $T$ tends to infinity, the
lower bound \eqref{eq:local} for one pole alone has the right
leading constant. The difficulty is now in the construction.
Removing all Euler factors at primes up to $z$ as in
Section~\ref{sec:construction} gives $2^{\pi(z)}$ progressions
after inclusion-exclusion. We can keep far fewer. In
\eqref{eq:negative} we only need an upper bound on the coefficient
multiplying $f$ in $H$. Negative coefficients are allowed.

\begin{lem}\label{lem:sieve}
For every integer $z\ge3$ there is a set $\mathcal D$ of squarefree
integers up to $D=z^{3/2}$ with $K=\#\mathcal D\ll D/(\log z)^3$
such that
\[
  \lambda(n)=\sum_{\substack{k\mid n\\k\in\mathcal D}}\mu(k)
\]
satisfies $\lambda(1)=1$, $\lambda(n)=0$ for $2\le n\le z$
and $\lambda(n)\le1$ for every $n$.
\end{lem}

\begin{proof}
Order the prime factors of a squarefree product of primes $\le z$
in decreasing order. Keep the empty product. Keep a product of an
even number of primes if it is at most $z$, and a product of an
odd number if it is at most $z$ after deleting its smallest prime.
This is a lower sieve by truncation of inclusion-exclusion
\cite{FI}.

Indeed all divisors used in the full inclusion-exclusion for
$n\le z$ are present. For any $n$, group the omitted terms in
the full sum according to the first initial segment of even
length whose product exceeds $z$. Its contribution together
with all its continuations is zero if there is another eligible
prime divisor of $n$ smaller than the last prime of this segment,
and one otherwise. Hence $\lambda(n)$ is at most the indicator
that $n$ has no prime divisor $\le z$.

For an odd number of at least three primes the last prime is at
most $\sqrt z$. This gives the bound on $D$. There are at most
$2z$ products of an even number of primes or of length one. For
longer odd products with last prime at most $z^{1/3}$ there are
at most $z^{4/3}$ choices. Otherwise the product must have the
form $p_1p_2p_3$ with $p_1>p_2>p_3>z^{1/3}$ and $p_2\le\sqrt z$.
For each $p_2$ there are at most
$\pi(z/p_2)\pi(p_2)\ll z/(\log z)^2$ choices for the other
two. Summing over $p_2$ proves the assertion.
\end{proof}

\subsect{A variant of the signed construction}
We take $z\to\infty$ with $z\le(\log q)^2$.
Put $t_0=u+\log z$, $T'=t_0-1$, $L=\log q+u-1$ and
\[
 S=\sum_{\substack{k\in\mathcal D\\(k,q)=1}}\frac{\mu(k)}k,
                                      \qquad |S|\ll\log z.
\]
Use $P^0=h-H+R$ as in \eqref{eq:P0}, now with
\begin{align*}
 H_a(t)&=d\sum_{\substack{n\ge1\\n\equiv a\bmod q}}
                    \lambda(n)n^{-1/2}f(t-\log n),\\
 R(t)&=\frac dq S\sqrt z\sum_{n\ge1}
                     n^{-1/2} f(t-\log(zn)).
\end{align*}
The second sum is over all positive integers. This choice avoids
multiplying the step of every progression by $z$ in the correction
of the pole. The signed family is supported on $[t_0,\infty)$ by
Lemma~\ref{lem:sieve}. With $s=1/2-w$, the transform of
$h_\chi-P^0_\chi$ at $w$ is $\wh f(w)$ times
\begin{equation}\label{eq:delayed}
 L^{(q)}(s,\ov\chi)\sum_{k\in\mathcal D}
                 \frac{\mu(k)\ov{\chi(k)}}{k^s}
          -\ind_{\chi=\mathbf 1}\frac dq S z^{1-s}\zeta(s).
\end{equation}
In the finite sum $\chi$ is extended by zero off the units
modulo $q$. The residues at $s=1$ cancel for the principal
character, and all the required zeros are retained.
At $s=0$, $L^{(q)}(s,\mathbf 1)=0$, whence
\begin{equation}\label{eq:signedcrit}
                   |M_+(P^0)|\ll 1+(d/q)z\log z .
\end{equation}

We justify the continuation in \eqref{eq:delayed} with the
following bound, for $t\ge L$, $X=e^t$, $j\ge0$ and $N>0$,
\begin{equation}\label{eq:delaytail}
      \abs{(P^0_a)^{(j)}(t)}
       \ll_{f,j,N} d X^{-1/2}K(1+X/(qD))^{-N}.
\end{equation}
Use the same Poisson calculation as for \eqref{eq:leading},
with steps $qk$ in $H_a$ and step $z$ in $R$. The two main
terms are both $(d/q)S\sqrt X\,\widetilde w_0(0)$,
with the notation of Section~\ref{sec:construction}.
For a step $l$, the nonzero frequencies after taking out
$d X^{-1/2}$ are bounded by a constant times
\[
   y\sum_{h\ne0}(1+|h|y)^{-N-2}\ll_N (1+y)^{-N},\qquad y=X/l.
\]
This is uniform even for $X<l$. The extra factor in $R$ is
$|S|z/q\ll1$. This gives \eqref{eq:delaytail} for $j=0$ and
the same argument applies to the derivatives.
On $t\le L$ the single term per class is still sufficient
for \eqref{eq:negative} since $\lambda(n)f\le f$.

\subsect{The two costs}
We give bounds for the same corrections as in
Section~\ref{sec:positive}, now supported on $[T',\infty)$.
Keep $B'>B$ fixed. The following constants are independent
of $z$ and $q$.

To cover $R$ on $t\le L$, add
\[
  C(d/q)|S|\sqrt z
      \sum_{1\le n\le q/z} n^{-1/2} Q(t-\log(zn)-u+1/2).
\]
By \eqref{eq:translate} this has $M_+\ll d\log z$ and
$M_-\ll (d/q)(\log z)\log q$.
The continuous correction $U_1$ with $T'$ instead of $T$
has $M_+=d c_f\log(q/z)$ and $M_-\ll d/z$ by
\eqref{eq:maincost}. On $[t_0+j,t_0+j+1]$ for $j\ge0$ its
shortfall is at most a constant times
\[
       d e^{-t_0/2} e^{-B'j},
\]
since the remaining tail of $e^{x/2}Q(x)$ starts at
$x\ge1+j$. Multiply this bound by a sufficiently large
constant times $Q(t-t_0-j+1/2)$ and sum over $j\ge0$.
This costs $O(d)$ at $M_+$ and $O(d/z)$ at $M_-$.

Finally cover $[L+j,L+j+1]$ using the $j$th summand of
\[
  C_N d K\sum_{j\ge0}e^{-(L+j)/2}(1+e^j/D)^{-N}
                                      Q(t-L-j+1),\qquad N>B'.
\]
This suffices by \eqref{eq:delaytail}. The two masses here are
$O(dK\log(2D))$ and $O(dK/q)$. All the corrections have
the required decay for fixed $q$ and preserve the jets.

For $M_+(P^0)$ use the signed integral \eqref{eq:signedcrit}.
To bound $M_-(P^0)$ in absolute value up to $L$, use
$|\lambda(n)|\le\tau(n)$ in $H_a$, where $\tau$ is the divisor
function, and $\sum_{n\le q}\tau(n)/n\ll(\log q)^2$.
The integral for $R$ is $O((d/q)(\log z)\log q)$ there.
Above $L$ use \eqref{eq:delaytail}. Since
$d\gg q/\log\log q$ for large $q$ by Mertens' estimate, all
these costs at $M_-$ are $O(d/z)$. Thus the positive interpolant
on $[T',\infty)$ satisfies
\begin{equation}\label{eq:trade}
  M_+(P)\le c_f d\log(q/z)+O\left(\frac{d z^{3/2}}{(\log z)^2}\right),
                 \qquad M_-(P)\ll d/z.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:delay}]
Take $z=\lceil C_0(\log q)^{2/3}\log\log q\rceil$ with $C_0$
sufficiently large and fixed. Then $T'\ge T_q$ in the first
assertion and the error in \eqref{eq:trade} is
$O(d\log q/\sqrt{\log\log q})$. In the second assertion $T'>T$
eventually and $M_-(P)=o(c_q)$. To increase $M_-$ to $c_q$
exactly, add a nonnegative multiple of $Q(t-T)$ to every class.
This increases $M_+$ by $O_T(c_q)=o(d\log q)$.
For the lower bounds use \eqref{eq:local} at a point of maximum.
In the first case $M_-\le e^{-T_q}M_+$ and in the second
$M_-=c_q$. This proves both equivalents.
\end{proof}

%% file: phase.tex
\section{A bounded phase with only primitive characters}\label{sec:phase}

We turn to complex interpolants. The functional equation for a
primitive character modulo $m$ will give a factor
$\tau(\chi)/\sqrt m$ up to a fourth root of unity, where
\[
  \tau(\chi)=\sum_{v\in G_m}\chi(v)e(v/m),\quad
  e(t)=\exp(2\pi i t),\quad G_m=(\Z/m\Z)^\times .
\]
Here and below $m\ge3$, $m\not\equiv2\bmod 4$ and $d=\varphi(m)$.
We write a star on a sum restricted to primitive characters
modulo $m$.

For prime $m$ the average of the Gauss factors is explicit
by character orthogonality. For composite $m$, the local
restriction to primitive characters may cost a factor for
each prime divisor. We will choose the weights in the average.

\begin{lem}\label{lem:weights}
There are complex numbers $w_\chi$ indexed by the primitive
characters modulo $m$ such that
\begin{align}
  \abs{\st_\chi w_\chi}&\ge \frac{3d}{16\sqrt m},
                                               \label{eq:total}\\
  \max_{u\in G_m}\abs{\st_{\chi(-1)=(-1)^j}
           w_\chi\frac{\tau(\chi)}{\sqrt m}\chi(u)}
                           &\le1\qquad (j=0,1).\label{eq:twist}
\end{align}
\end{lem}

\begin{proof}
We construct a function $F$ of modulus one on $G_m$
with only primitive characters in its Fourier expansion
and with large correlation with $e(\bar u/m)$, where $\bar u$
is the multiplicative inverse of $u$. For $p^a\parallel m$ put
\[
   v_p\equiv (u m/p^a)^{-1}\pmod{p^a},
                      \qquad 1\le v_p<p^a.
\]
By the Chinese remainder theorem $e(\bar u/m)=\prod e(v_p/p^a)$.
Use the same factor for $a\ge2$ and change its denominator by
one for $a=1$. Thus
\begin{equation}\label{eq:phase}
    F(u)=\prod_{\substack{p^a\parallel m\\a\ge2}}e(v_p/p^a)
                         \prod_{p\parallel m} e(v_p/(p-1)).
\end{equation}

The average of $F$ on every fibre of $G_m\to G_{m/p}$ is zero.
Indeed, for $a\ge2$ the variable $v_p$ visits the $p$ lifts of a
fixed unit modulo $p^{a-1}$, and their phases sum to zero.
For $a=1$ the prime is odd, by the condition on $m$.
The variable $v_p$ visits $1,\ldots,p-1$, giving all the
$(p-1)$st roots of unity. This is the reason for the change
of denominator. Every imprimitive character factors through
one of the maps just used. Hence
\[
                  F(u)=\st_\chi V_\chi\chi(u).
\]
On the other hand, the $v_p$ vary independently as $u$ runs
over $G_m$, so
\begin{align}
  \frac1d\abs{\sum_{u\in G_m} F(u)e(-\bar u/m)}
    &=\prod_{p\parallel m}\frac1{p-1}
         \abs{\sum_{v=1}^{p-1}e\left(\frac{v}{p(p-1)}\right)}
       \ \ge\ \prod_{p\parallel m}\cos(\pi/p).\label{eq:correlation}
\end{align}
For the inequality rotate each local sum by $e(-1/(2p))$
and take its real part. At $p=3$ the lower bound is $1/2$.
For primes $p\ge5$ write $p=2n+5$ with $n\ge0$. Then
\[
          \cos(\pi/p)\ge1-\frac{5}{p^2}
                     \ge1-\frac5{4(n+2)(n+3)} .
\]
The losses on the right sum to $5/8$ over all $n\ge0$.
The product in \eqref{eq:correlation} is therefore at least
$(1-5/8)/2=3/16$.

Set $w_\chi=V_\chi\ov{\tau(\chi)}/\sqrt m$.
The substitution $v=\bar u$ gives
\[
      \st_\chi w_\chi
       =m^{-1/2}\sum_{u\in G_m}F(u)e(-\bar u/m).
\]
This proves \eqref{eq:total}. For primitive $\chi$ the Gauss
sum has modulus $\sqrt m$ \cite{IK}, so the sum
inside \eqref{eq:twist} is
$(F(u)+(-1)^jF(-u))/2$. This proves \eqref{eq:twist}.
\end{proof}

The dependence on $d$ and $m$ in \eqref{eq:total} is of optimal
order under \eqref{eq:twist}. Indeed, by orthogonality,
$\st_\chi |w_\chi|^2\le2$. The number of primitive characters is
\[
   \prod_{p\parallel m}(p-2)
         \prod_{\substack{p^a\parallel m\\a\ge2}}
                          p^a(1-1/p)^2 \le d^2/m.
\]
This follows by subtracting the number of characters at the
previous prime power and then using the Chinese remainder theorem.
Cauchy--Schwarz gives the upper bound $\sqrt2\,d/\sqrt m$.

%% file: reciprocal.tex
\section{A lower bound for complex interpolants}\label{sec:reciprocal}

In this section $m=q$ unless $q\equiv2\bmod4$, in which case
$m=q/2$. Reduction identifies $G_q$ with $G_m$. In particular
the character sums acting on $P$ are unchanged. In a Dirichlet
series for a primitive character modulo $m$ we extend it by
zero outside the units modulo $m$, including when $q=2m$.

\begin{prop}\label{prop:localized}
Let $1/2<\alpha<B$. Suppose $P$ has the support and decay of
Section~\ref{sec:price} and satisfies \eqref{eq:zeros} for the
characters of conductor $m$. Then
\begin{equation}\label{eq:localize}
  \int_{\R} \av{\abs P}(t)
      \min\big((e^t/m)^\alpha,(e^t/m)^{1/2}\big)\dd t
                                 \gg_\alpha d/\sqrt m .
\end{equation}
\end{prop}

\begin{proof}
Put $A=h-P$. Choose a small open interval $J$ about
$u=\inf\supp f$ whose right endpoint lies strictly below both
$T$ and $u+\log2$. We can find a real $b\in C_c^\infty(J)$
with
\begin{equation}\label{eq:cancel}
   \int fb=1,\qquad
   \wh b(-z)=0\quad(z\in 1/2+\Z_{\ge0},\ z\le\alpha).
\end{equation}
Indeed, if every $b$ satisfying the vanishing conditions were
orthogonal to $f$, the functional $b\mapsto\int fb$ would
factor through the finite list of moments. Thus $f$ on $J$
would be a linear combination of the corresponding exponentials.
It vanishes on the part of $J$ to the left of $u$ but does not
vanish identically on $J$.

For each primitive character $\chi$ modulo $m$ we have
\begin{equation}\label{eq:start}
  1=\frac1{2\pi i}\int_{\rr z=-1}
     \frac{\wh{A_\chi}(z)\wh b(-z)}{L(1/2-z,\ov\chi)}\dd z .
\end{equation}
Expanding the reciprocal in its absolutely convergent Dirichlet
series gives
\[
   \sum_{n\ge1}\frac{\mu(n)\ov{\chi(n)}}{\sqrt n}
                    \int A_\chi(t)b(t+\log n)\dd t.
\]
Only $n=1$ contributes by our choice of $J$. Its term from
$P$ is zero and the remaining integral equals one.

\subsect{Moving the line}
Move the integral in \eqref{eq:start} to $\rr z=\alpha$.
The functional equation identifies the nontrivial zeros in
the denominator with the points in \eqref{eq:zeros}, with their
orders. The numerator cancels them by the full jet conditions.
The possible poles at trivial zeros, including those on the
new line, are removed by \eqref{eq:cancel}.

Here are details justifying the move for fixed $m$.
The logarithmic derivative of a primitive Dirichlet $L$-function
in a fixed vertical strip at large height $y$ is
\begin{equation}\label{eq:logderivative}
    \frac{L'}{L}(s,\chi)
       =\sum_{|\Im\rho-y|\le1}\frac1{s-\rho}
           +O_{m,\alpha}(\log(2+|y|)),\qquad \Im s=y ,
\end{equation}
away from its zeros, for the strips used here.
This follows by subtracting the logarithmic derivatives of the
Hadamard product of the completed function at $s$ and at a
point of real part $>1$ at the same height
\cite[Chapter 5]{IK}. Outside the indicated range the differences
are $O_\alpha(|\Im\rho-y|^{-2})$, and each unit interval
contains $O_m(\log(2+|y|))$ zeros at height $y$. Stirling's
formula treats the gamma factor. The same argument for zeta
uses the pole-cleared completion.

In any sufficiently distant unit interval we can choose a
height at distance $\gg_m 1/\log(2+|y|)$ from every zero
ordinate by excluding short intervals about the nearby ones.
Using \eqref{eq:logderivative} and integrating horizontally
from the absolutely convergent region bounds $1/L$ by
$\exp(O_{m,\alpha}(\log^2(2+|y|)))$ at these heights.
Insert $\exp(\epsilon z^2)$, $\epsilon>0$, before moving
the line. The horizontal pieces tend to zero in both directions.
Remove this factor on the two verticals by dominated convergence,
using the formula below on the right. No bound depending on
the chosen heights is used after the move.

\subsect{The kernel on the right}
For $\chi(-1)=(-1)^j$, the functional equation reads
\begin{equation}\label{eq:reciprocal}
 \frac1{L(1/2-z,\ov\chi)}
   =i^{-j}\frac{\tau(\chi)}{\sqrt m}m^{-z}
       \frac{\gr(1/2+j-z)}{\gr(1/2+j+z)}
        \frac1{L(1/2+z,\chi)}.
\end{equation}
For $x>0$ put
\[
  \Phi_j(x)=\frac1{2\pi i}\int_{\rr z=\alpha}
        x^z\wh b(-z)
        \frac{\gr(1/2+j-z)}{\gr(1/2+j+z)}\dd z .
\]
By \eqref{eq:cancel} there are no poles in the closed strip
$0\le\rr z\le\alpha$. The quotient has polynomial growth at
large height by Stirling's formula and $\wh b$ has rapid decay.
We can also integrate on $\rr z=0$, so that
\begin{equation}\label{eq:phibound}
 \abs{\Phi_j(x)}\ll\min(x^\alpha,1),\qquad
 \sum_{n\ge1}\frac{\abs{\Phi_j(x/n)}}{\sqrt n}
                  \ll\min(x^\alpha,\sqrt x).
\end{equation}
For $x\le1$ sum $x^\alpha n^{-1/2-\alpha}$. For $x>1$ split
at $n=x$. In particular the second bound holds at the weight
$\sqrt x$ without estimating an absolute Dirichlet series on
its line of convergence.

Use \eqref{eq:reciprocal} on $\rr z=\alpha$ in the shifted
version of \eqref{eq:start}. Expand $1/L(1/2+z,\chi)$ and
$\wh{A_\chi}(z)$ there. Absolute convergence follows from
$1/2<\alpha<B$. We obtain
\begin{equation}\label{eq:one}
    1=i^{-j}\frac{\tau(\chi)}{\sqrt m}
       \int_\R A_\chi(t)\sum_{n\ge1}
       \frac{\mu(n)\chi(n)}{\sqrt n}
                      \Phi_j\left(\frac{e^t}{mn}\right)\dd t .
\end{equation}

\subsect{Summing the phases}
Multiply \eqref{eq:one} by $w_\chi$ from Lemma~\ref{lem:weights}
and sum over primitive characters. For the component $A_g(t)$ and
$(n,m)=1$ the character appears as $\chi(n/g)$. The kernel
depends only on the parity. Thus \eqref{eq:total} and
\eqref{eq:twist} give
\[
   \frac{3d}{16\sqrt m}
      \le \int_\R \av{\abs A}(t)
         \sum_{j=0}^1\sum_{n\ge1}
              \frac{\abs{\Phi_j(e^t/(mn))}}{\sqrt n}\dd t .
\]
Apply \eqref{eq:phibound}. The contribution from $h$ is
$O(m^{-\alpha})$ since $\av{|h|}=|f|$ has fixed compact
support. This is $o(d/\sqrt m)$, proving \eqref{eq:localize}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:complex}]
Choose $\beta<\alpha<B$. For $x>0$ we have
$\min(x^\alpha,\sqrt x)\le x^\beta$. Since $q/2\le m\le q$,
Proposition~\ref{prop:localized} yields the lower bound.
Proposition~\ref{prop:signed} gives the upper bound, and
Section~\ref{sec:positive} gives it with positivity when
$\beta>1/2$.
\end{proof}

\begin{cor}\label{cor:window}
Under the hypotheses of Proposition~\ref{prop:localized}, suppose
$\norm{P}_\beta\le C d q^{\beta-1/2}$ with $1/2\le\beta<\alpha$
and fixed $C$. There is $K$ independent of $q$ such that
\[
      \int_I e^{\beta t}\av{\abs P}(t)\dd t\gg d q^{\beta-1/2},
 \qquad
 I=\begin{cases}
     [\log q-K,\infty) &(\beta=1/2),\\
     [\log q-K,\log q+K] &(\beta>1/2).
   \end{cases}
\]
\end{cor}

\begin{proof}
Outside $I$ the ratio $\min(x^\alpha,\sqrt x)/x^\beta$
with $x=e^t/m$ is uniformly small when $K$ is large. The
assumed norm bound then makes the contribution there less
than half the lower bound in \eqref{eq:localize}.
\end{proof}

%% file: several.tex
\section{Several rational classes}\label{sec:several}

For fixed distinct rationals the leading positive cost involves
a maximum, although the signed construction uses a sum.

\begin{thm}\label{th:several}
Let $a_1,\ldots,a_k$ be fixed distinct nonzero rationals and
let $q\to\infty$ through integers coprime to all their numerators
and denominators. Take nonzero real $f_i$ of compact support
and class $C^\infty$ as in Section~\ref{sec:price}. Use
\[
        h_a=d\sum_{i=1}^k\ind_{a=a_i\bmod q} f_i,\qquad
         h_\chi=\sum_{i=1}^k\ov{\chi(a_i)} f_i
\]
in place of the single input in \eqref{eq:zeros}. Theorems
\ref{th:positive}, \ref{th:single} and \ref{th:complex} hold
with $c_f=\max_i c_{f_i}$ and $v=\max_i\sup\supp f_i$.
Theorem~\ref{th:delay} holds if all $f_i\ge0$. The constants may
also depend on the fixed rationals and functions.
\end{thm}

\begin{proof}
After multiplying all the labels by a common denominator we can
use fixed distinct nonzero integers $a_i$. For large $q$ they
are distinct modulo $q$. All support and decay estimates for
sums of translates hold by addition with constants depending
on this fixed list. We detail the points where addition would
lose a leading constant or cancellation could occur.

\subsect{One correction for all the classes}
Let $u=\min_i\inf\supp f_i$. In the signed construction use
a single $A$ larger than every $|a_i|$ and with $u+\log A>T$.
Translate the $i$th construction multiplicatively to the class
$a_i$. Replace $L$ everywhere by $\log q+u-C$ with $C$ fixed
so large that $2e^{-C}\max_i|a_i|<1$.
Up to $L$, two terms in a class would require
\[
       a_i n\equiv a_j n'\pmod q,\qquad
                    n,n'\le q e^{-C}.
\]
Thus $a_i n=a_j n'$ as integers. If $n$ and $n'$ are both free
of prime factors up to $A$, cancel $\gcd(a_i,a_j)$ from the
labels in this equality. The remaining two coprime integers
must divide $n'$ and $n$, respectively. Both have absolute
value one and their signs agree. Hence $i=j$ and $n=n'$.

It follows that \eqref{eq:negative} for the sum holds with
$\max_i c_{f_i}$. We use one continuous correction of that size
and cover the other errors by addition. For the growing delay
of Section~\ref{sec:delay}, the same argument applies to
$\lambda(n)>0$, since the proof of Lemma~\ref{lem:sieve} shows
that such $n$ have no prime divisor $\le z$. Terms with
$\lambda(n)\le0$ need no correction there because $f_i\ge0$.
This proves the upper bounds.

\subsect{The conductor term}
Apply \eqref{eq:upperS} at a label $a_i$ realizing the maximum.
The diagonal contribution to \eqref{eq:conductor} is unchanged
with $f_i$ in place of $f$. A second label $a_j$ contributes
through $A_{q/p^l}$ only if $q/p^l\mid a_i-a_j$, in which case
$\varphi(q/p^l)$ is bounded. Its total contribution to the
conductor term is $O((\log q)\int b)$, which is absorbed by
the $O(d\int b)$ error. If every $f_i\le0$, instead choose $b$
supported in $(v,T)$, so the entire conductor term vanishes.
The gamma term at $a_i$ is at least $d\int f_i D_+b>0$
by the disjoint supports. The prime terms remain nonnegative.
The proof of Lemma~\ref{lem:local} uses only the bound $O(d\log q)$
for fixed tests on the input. The contribution at the fixed
modulus $r$ in the proof of Theorem~\ref{th:single} stays bounded.
This proves the positive lower bounds.

\subsect{Separation in the primitive average}
For any fixed rational $y\ne0,1$ that is a unit modulo $m$,
the weights of Lemma~\ref{lem:weights} satisfy
\begin{equation}\label{eq:offlabel}
    \st_\chi w_\chi\chi(y)
         =\frac1{\sqrt m}\sum_{l\in G_m} F(yl)e(-\bar l/m)
         =o(d/\sqrt m).
\end{equation}
Indeed, normalize the sum over $l$ by $d$ and factor it over
the prime powers of $m$ as in \eqref{eq:correlation}.
Each factor has modulus at most one. For $p^a\parallel m$ with
$a\ge2$ the factor is the average over units $v\bmod p^a$
of $e((y^{-1}-1)v/p^a)$. This vanishes unless $p^{a-1}$
divides the numerator of $y^{-1}-1$, by summing first over
the $p$ lifts. For $a=1$, replacing the phase in
\eqref{eq:phase} by the original additive phase changes the
average by $O(1/p)$. The resulting average is $-1/(p-1)$
except at the finitely many primes dividing the same numerator.
The largest prime power dividing $m$ tends to infinity.
This proves \eqref{eq:offlabel}.

Choose $i$ with $\inf\supp f_i=u$ and use $f_i$ in
\eqref{eq:cancel}. The left side of \eqref{eq:one} now equals
$\sum_j\ov{\chi(a_j)}\int f_j b$. Multiply by
$w_\chi\chi(a_i)$ and sum over primitive characters. The $i$th
term has modulus at least $3d/(16\sqrt m)$, and each other term
is $o(d/\sqrt m)$ by \eqref{eq:offlabel}. On the right the extra
factor $\chi(a_i)$ only changes the unit at which we use
\eqref{eq:twist}. This proves the remaining lower bound.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, programming, bibliographic
checks and internal reviews. The accompanying Lean file proves the local
phase estimate, the numerical product bound and finite
Fourier identities under their stated hypotheses. The Python
supplement checks examples of the averages, conductors and
phases. The analytic arguments and the main theorems are
proposed proofs without formal verification. No part is
claimed to have been verified and understood by a human.

%% file: references.tex
\Needspace{10\baselineskip}